\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,booktabs,microtype}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{16314A}
\definecolor{accent}{HTML}{006B69}
\hypersetup{colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,pdfauthor={Ching-Ling Hsu},pdftitle={Can Finer Phase Resolution Compensate for Restricted Basis Changes? Exact and Approximate Synthesis of the Equality Phase}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{prop}{Proposition}

\theoremstyle{definition}\newtheorem{definition}{Definition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\sub}[1]{\par\medskip\noindent{\sffamily\bfseries\color{accent}#1}\par\nobreak\smallskip}
\newcommand{\sect}[1]{\section{\textcolor{ink}{#1}}}
\begin{document}
\thispagestyle{plain}

\noindent{\LARGE\bfseries\color{ink}Can Finer Phase Resolution\\Compensate for Restricted Basis Changes?\par}
\medskip
\noindent{\large\color{accent}Exact and Approximate Synthesis of the Equality Phase}
\par\medskip
\noindent\textbf{Ching-Ling Hsu}\\
{\small Department of Physics, Chung Yuan Christian University, Taoyuan, Taiwan\par}
\begin{abstract}
\noindent We ask whether finer phase resolution can compensate for restricted basis changes in synthesizing the equality phase on two $n$-qubit registers. In our ancilla-free model, each diagonal instruction contributes a product of register functions on a grid of spacing $\pi/Q$, with $Q=2^b$. Hadamards are allowed only on a fixed set of active input positions. With at most one such position, exact synthesis requires at least $2^{n-1}-1$ products at every resolution. Two positions, one per register, suffice for exact synthesis with at most $66n^2$ products and Hadamards combined at $b=1$, or $27n^2/4$ at $b=2$. The answer changes at any fixed operator-error tolerance $0<\epsilon<2\sin(\pi/8)$ up to global phase. With zero or one active position, polynomial product cost is then possible if and only if $Q=\Omega(n/\log n)$. We obtain this threshold by combining a block determinant argument, a modular rank bound and a Reed--Solomon construction. The main bounds are formalized in Lean~4 in block coordinates (Section~10).
\end{abstract}

\section{\textcolor{ink}{Introduction}}
\emph{Can finer phase control compensate for restricted access to basis changes?} We study this question for the equality phase on two $n$-qubit registers,
\[
 V\ket{x,y}=(-1)^{[x=y]}\ket{x,y},\qquad x,y\in\{0,1\}^n.
\]
Does the answer change if we allow a fixed error in place of exact synthesis?

Consider an idealized control architecture in which diagonal interactions are available throughout the system, but only a fixed set $\mathcal A$ of input positions admits basis changes. Every instruction commutes with $Z_j$ for $j\notin\mathcal A$. Fixing these conserved eigenvalues gives invariant sectors of dimension $2^h$, where $h=|\mathcal A|$. Finer phase settings preserve this decomposition. Allowing basis changes at one more position merges pairs of sectors, doubling their dimension. Repeated rotations at a single position still act within two-dimensional sectors. The sector dimension $2^h$ plays a role analogous to the width of a branching program, a resource whose computational significance is well established in both classical and quantum settings \cite{amp,barrington}. Here, however, the active qubits themselves carry input data, and there is no separate workspace: the circuit must implement a prescribed unitary on the entire input space, not merely evaluate a function of the input. The sector structure motivates counting distinct positions alongside conventional counts and layers of basis changes \cite{shi}.

We count the separable terms $f(x)g(y)$ in the diagonal generators across the entire sequence, including repetitions. This product count $R$ isolates the factorization cost of the interactions. The model leaves the physical cost of evaluating the register functions unspecified. Intervening basis changes can make successive stages noncommuting, so the rank of a single logarithm need not capture the cost of the sequence.

\sub{From generators to phase tables}

For a fixed bipartite generator $G$, the minimum number of terms in an unrestricted expansion $G=\sum_r A_r\otimes B_r$ is its operator Schmidt rank \cite{nielsen}. For diagonal $G$, write
\[
 G=\sum_{x,y} X_{xy}\,|x\rangle\langle x|\otimes |y\rangle\langle y|.
\]
The local projectors are orthonormal in the Hilbert--Schmidt inner product, so this rank is exactly the matrix rank of $X$. We measure phases in units of $\pi$, so the evolution is $e^{\ii\pi G}$.

The resolution $b$ constrains product values to $2^{-b}\Z$ while allowing real factors. The synthesis tolerance $\epsilon$ bounds the operator error of the entire circuit up to one common phase.

\sub{Why equality?}
A circuit can accumulate a phase proportional to Hamming distance using at most $2n$ products for any on-grid phase increment, since $[x_j\ne y_j]=x_j(1-y_j)+(1-x_j)y_j$. Equality uses the same comparisons but asks whether \emph{all} bits agree. One natural generator for $V$ has table $I_d$ of rank $d=2^n$. How much of that cost survives the freedom to choose the phases?

Without basis changes, exact synthesis up to a common phase allows every table of the form
\[
 X=I_d+2K+\lambda J,\qquad K\in\Z^{d\times d},
\]
subject to the grid, with $J$ the all-ones matrix. At $b=0$ every integer matrix $K$ is allowed when $\lambda=0$. For a fixed grid table the least number of admissible products equals its rank (Section~3). The exact cost therefore involves minimizing over all admissible representatives.

Approximation changes the picture even before phase periodicity enters. For fixed $0<\eta<1/2$, the least real rank of a matrix within $\eta$ of $I_d$ entrywise is $\Theta_\eta(\log d)$ \cite{alon}. For the upper bound, take the Gram matrix of $d$ independent random sign vectors of length $k$, normalized to unit length. The probability of any off-diagonal magnitude above $\eta$ is at most $d^2 e^{-k\eta^2/2}$ by a standard tail bound. Thus $k=O_\eta(\log d)$ suffices. Entrywise error $\eta$ gives operator error at most $\pi\eta$ after exponentiation. This argument leaves open how coarse the phase grid can be when we allow all periodic representatives and one active position. Worst-case operator error keeps a missed sign visible even among exponentially many entries.

\sub{When can resolution compensate for restricted control?}
With at most one active position, exact synthesis requires $R\ge 2^{n-1}-1$ at every resolution. Even arbitrary data-independent rotations preserve a determinant constraint in each sector. The full determinant used in related synthesis bounds \cite{nie} carries no such information here, since $\det V=1$.

One active position in each register suffices for exact synthesis with $R+N_H\le66n^2$ at $b=1$. The construction uses commutators to implement conjunctions. If either child returns the identity, so does its commutator with the other child \cite{barrington,gs}. Both exact constructions use terms supported on at most three input qubits.

For any fixed $0<\epsilon<2\sin(\pi/8)\approx0.765$, zero or one active position permits polynomial product cost exactly when $2^b=\Omega(n/\log n)$. Thus finer control can restore polynomial cost at fixed positive error, even without basis changes. The diagonal construction uses code evaluations that may depend on a whole register.

\sect{Model and results}
\begin{definition}[Equality phase]
Put $d=2^n$, $n\ge1$. For $x,y\in\{0,1\}^n$ let
\[
 V\ket{x,y}=(-1)^{[x=y]}\ket{x,y}.
\]
One product instruction acts diagonally by $\exp(\ii\pi f(x)g(y))$. For an integer $b\ge0$, set $Q=2^b$. For every $x,y$, the value $f(x)g(y)$ belongs to $Q^{-1}\Z$ before reduction modulo $2$. Factors may be real. Constant factors are allowed.
\end{definition}

\begin{definition}[Circuits and costs]
An ancilla-free circuit is a sequence of $R$ product instructions and $N_H$ Hadamards, counted with multiplicity. All Hadamards act on a fixed set $\mathcal A$ of at most $h$ input positions. At $h=2$ our constructions choose corresponding bits, one per register. There are no free permutations, measurements or feedforward. Input and output labels coincide. We call $b=0,1,2$ the integer, half and quarter grids, respectively. We leave table storage, local evaluation and unwrapped phase magnitudes unpriced.
For the spectral norm define
\[
 \Delta(U,V)=\min_{\theta\in\R}\|U-e^{\ii\theta}V\|_{\rm op}.
\]
Let $R_h(n,b,\epsilon)$ be the minimum $R$ over these circuits with $\Delta(U,V)\le\epsilon$, without a bound on $N_H$. The identity has $\Delta(I,V)=\sqrt2$ since both target signs occur.
\end{definition}
For the one-position lower bounds we also allow arbitrary data-independent one-qubit unitaries in place of Hadamards on that position.

\begin{theorem}[Phase resolution and basis access]\label{th:main}
Let $n\ge1$ and let $N_H$ count Hadamards.
\begin{enumerate}
\item[(i)] \textbf{Exact synthesis with restricted access.} For $h\in\{0,1\}$ and every integer $b\ge0$,
\[
 R_h(n,b,0)\ge 2^{n-1}-1.
\]
\item[(ii)] \textbf{Exact synthesis with two positions.} For every $n\ge1$, one position per register suffices to implement $U=V$ with zero global phase and
\[
 R+N_H\le 66n^2\quad(b\ge1),\qquad
 R+N_H\le 27n^2/4\quad(b\ge2).
\]
\item[(iii)] \textbf{Approximate synthesis with restricted access.} Fix $0<\epsilon<2\sin(\pi/8)$. For either $h=0$ or $h=1$ and any nonnegative integer schedule $b(n)$,
\[
 R_h(n,b(n),\epsilon)=n^{O(1)}
 \quad\Longleftrightarrow\quad
 2^{b(n)}=\Omega(n/\log_2 n).
\]
Uniformly over dyadic $1\le Q\le n/\log_2 n$, both models satisfy $\log_2 R_h(n,b,\epsilon)=\Theta_\epsilon(n/Q)$ as $n\to\infty$.
\end{enumerate}
\end{theorem}
Section 3 proves (i). Section 6 and Appendix A prove (ii) at $b=2$ and $b=1$, respectively. Sections 4--5 prove (iii). A finer dyadic grid can implement a coarser one exactly.

\sect{The invariant of one active position}
\sub{Diagonal baseline}
For a table $X\in Q^{-1}\Z^{d\times d}$ of rank $r$, choose an integer basis for the column lattice of $QX$. Its rank equals the rational rank of $QX$, hence its real rank by the minor criterion. The basis columns and the integer coordinates of the original columns give $QX=LM$ with integral factors of inner dimension $r$. Expanding $(L/Q)M$ produces $r$ grid products. Each product has rank at most one, proving minimality.

For an exact representative $X=I_d+2K+\lambda J$, the determinant of $I_d+2K$ is odd and $J$ has rank one. Hence $d-1\le R_0(n,b,0)\le d$, where the upper bound uses the $d$ individual diagonal indicators.

\sub{One active position}
By symmetry write $x=(a,u)$ and $y=(c,v)$ with $a$ the active bit, $c$ its counterpart and $u,v$ labels of size $D=2^{n-1}$. If $h=0$, designate one unused position. All labels $z=(u,c,v)$ are conserved, giving two-dimensional blocks $U_z,V_z$. Write $p_\ell$ for the exponent in units of $\pi$ of product $\ell$.

\begin{lemma}[Block reduction]\label{lem:block}
For a real constant $\kappa$ independent of $z$,
\[
 \det U_z=e^{\ii\pi(\kappa+S_z)},\quad
 S_z=\sum_{\ell=1}^R\big(p_\ell(0,z)+p_\ell(1,z)\big),\quad
 \det V_z=(-1)^{[u=v]} .
\]
For fixed $c$, the matrix $M_{uv}=Q S_{u,c,v}$ is integral and has real rank at most $R$.
\end{lemma}
\begin{proof}
Multiply determinants. One-qubit gates contribute the same factor on all blocks. In each product the sum over $a$ replaces $f_\ell$ by $f_\ell(0,u)+f_\ell(1,u)$, leaving $g_\ell(c,v)$ unchanged. This is one outer product, and grid membership follows by addition. Exactly one value of $a$ is marked when $u=v$.
\end{proof}

Choose the minimizing $\theta$ in $\Delta$ and let $\lambda=2\theta/\pi-\kappa$. If $\Delta\le\epsilon$, each eigenphase of $e^{-\ii\theta}V_z^\dagger U_z$ has absolute principal value at most $2\arcsin(\epsilon/2)$. Adding both eigenphases yields
\begin{equation}\label{eq:arc}
 \dist\big(S_z-\lambda-[u=v],2\Z\big)
 \le \tfrac4\pi\arcsin(\epsilon/2).
\end{equation}
For the error range in Theorem~\ref{th:main}(iii) the right side is strictly less than $1/2$. This separates the residues into two open semicircles. The offset is common to the entire matrix. Independent phase choices for different blocks would invalidate the reduction.

\sub{A direct test used in Lean}
Let $W=e^{-\ii\theta}V_z^\dagger U_z$ have entries $a,b',c',d'$ in row order. The squared errors on the two basis states are $2-2\Re a$ and $2-2\Re d'$. Both are below $2-\sqrt2$. Thus $(\Re a)(\Re d')>1/2$. Unit column lengths give
\[
 (\Im a)^2+|c'|^2<1/2,\qquad (\Im d')^2+|b'|^2<1/2.
\]
Using $2xy\le x^2+y^2$ gives $(\Im a)(\Im d')+\Re(b'c')<1/2$. Hence $\Re\det W>0$, which yields the required open semicircle directly.

\begin{lemma}[Exact synthesis and grid locking]\label{lem:lock}
For $h\le1$, even allowing arbitrary data-independent one-qubit gates on the active position, $\Delta(U,V)<2\sin(\pi/(8Q))$ implies $R\ge D-1$. At zero error the same bound holds without a grid constraint.
\end{lemma}
\begin{proof}
In the stated window the right side of \eqref{eq:arc} is below $1/(2Q)$. The residues of $S_z-[u=v]$ modulo two lie in a common arc of length less than $1/Q$. Since they are grid points they coincide, say at $\lambda_0$. At zero error this follows directly from \eqref{eq:arc} with $\lambda_0=\lambda$, even for real products.

Fix $c$ and let $S^{(c)}=(S_{u,c,v})_{u,v}$ be the resulting $D\times D$ matrix. The outer-product argument of Lemma~\ref{lem:block} gives $\rank S^{(c)}\le R$. Subtracting $\lambda_0 J$ gives $I_D$ plus an even integer matrix, whose determinant is odd. Thus $D\le\rank S^{(c)}+1\le R+1$, proving Theorem~\ref{th:main}(i).
\end{proof}

\sect{A modular rank bound beyond grid locking}
\begin{theorem}[Product lower bound]\label{th:lucas}
Let $U$ use $R$ products on the grid $Q=2^b$ and arbitrary data-independent one-qubit gates on at most one fixed input position, with no ancillas. If $\Delta(U,V)<2\sin(\pi/8)$, then
\begin{equation}\label{eq:binomial}
 \binom{R+Q}{Q}\ge D=2^{n-1}.
\end{equation}
\end{theorem}
\begin{proof}
Fix $c=0$ in Lemma~\ref{lem:block} and put $t=Q\lambda-Q/2$. Modulo $2Q$, off-diagonal entries of $M$ lie in $(t,t+Q)$ and diagonal entries lie in $(t+Q,t+2Q)$. Take $s=-\lfloor t\rfloor-1$. After this shift the integer residues are respectively in $[0,Q-1]$ and $[Q,2Q-1]$. Strictness excludes ambiguous endpoints even for integer $t$. Increase $s$ by a common multiple of $2Q$ so every $M_{uv}+s$ is nonnegative.

Use the binary digit identity from Lucas' theorem. For $m\ge0$, the parity of $\binom mQ$ is the bit of $m$ at position $b$. Indeed, over $\mathbb F_2$ expand $(1+X)^m$ as the product of $1+X^{2^j}$ over set bits $j$ of $m$ and compare the coefficient of $X^Q$. Therefore
\[
 A_{uv}=\binom{M_{uv}+s}{Q}\quad\text{satisfies}\quad A\equiv I_D\pmod 2 .
\]
The determinant is odd and $\rank_{\R} A=D$.

Apply the entrywise polynomial rank lemma \cite[Lemma 2.3]{alon}, also stated in \cite[Lemma 10]{bukh}, to $P(w)=\binom{w+s}{Q}$ over $\R$. For completeness, write $M_{uv}=\langle r_u,w_v\rangle$ with vectors of length $R$. Expanding $P$ gives outer products of matching monomials of total degree at most $Q$. There are $\binom{R+Q}{Q}$ including the constant. The rank bound uses real factors and the parity step uses integer entries. No integral rank factorization is needed.
\end{proof}
\sub{Necessity in Theorem 1(iii)}
A multiset of size $Q$ from $R+1$ symbols has a sorted word representative. Thus $\binom{R+Q}{Q}\le(R+1)^Q$. For $n\ge2$, Theorem~\ref{th:lucas} forces $R\ge1$, so
\[
 n/Q\le \log_2 R+2.
\]
If $R\le n^p$ eventually, then $Q\ge n/((p+2)\log_2 n)$ eventually. When $n\ge16$ and $Q\le n/\log_2 n$, we have $n/Q\ge4$, giving $\log_2 R\ge n/(2Q)$. In particular, $Q=o(n/\log n)$ forces superpolynomial cost.

\sect{Diagonal synthesis by polynomial evaluation}
We use the standard Reed--Solomon evaluation code \cite{rs}. Codes for equality also arise in communication protocols \cite{jacobs}. Here each agreement contributes a legal dyadic phase product.
\begin{prop}[Agreement construction]\label{prop:code}
Let $q$ be a prime power, $q^K\ge 2^n$, and $K\le L\le q$, where $L$ is a power of two dividing $Q$. There is a diagonal circuit with
\[
 R\le Lq,\qquad
 \Delta(U,V)\le 2\sin\left(\frac{\pi(K-1)}{4L}\right).
\]
\end{prop}
\begin{proof}
Assign distinct polynomials of degree less than $K$ over $\mathbb F_q$ to the inputs. Evaluate at $L$ distinct field points, writing the values as $C_t(x)$. Accumulate the exponent
\[
 X_{xy}=\frac1L\sum_{t=1}^L\sum_{w\in\mathbb F_q}
 [C_t(x)=w]\,[C_t(y)=w].
\]
Each term is either zero or $1/L$, so meets the grid constraint. Equality gives $X_{xx}=1$. For different inputs the difference polynomial has at most $K-1$ roots. Hence the eigenphases of $V^\dagger U$ lie in $[0,\pi(K-1)/L]$. Centering this arc by a common phase proves the bound. Without centering, the bound is $2\sin(\pi(K-1)/(2L))$.
\end{proof}

\sub{A uniform cost bound and the sufficient precision}
Use any dyadic $L\le Q$ and choose
\[
 K=1+\lfloor 2\epsilon L/\pi\rfloor,\qquad
 q=2^{\lceil\max\{\log_2 L,n/K\}\rceil}.
\]
Since $0<2\epsilon/\pi<1$, we have $1\le K\le L$. Also $L\le q$ and $q^K\ge 2^n$. Proposition~\ref{prop:code} gives $\Delta\le\pi(K-1)/(2L)\le\epsilon$. Since $K\ge2\epsilon L/\pi$, this construction satisfies
\[
 \log_2 R\le 1+2\log_2 L+\frac{\pi n}{2\epsilon L}.
\]
Take $t=\min(b,\lfloor\log_2 n\rfloor)$ and $L=2^t$. Then $n/L\le n/Q+2$. For either $h=0,1$ and $n\ge2$, the resulting bound is
\[
 \log_2 R_h\le 1+2\log_2 n+\frac{\pi}{2\epsilon}(n/Q+2).
\]
If $Q\ge c n/\log_2 n$ eventually for some $c>0$, this is $O_{c,\epsilon}(\log n)$. Together with Section 4 this proves the equivalence. For $n\ge16$ and $Q\le n/\log_2 n$, we obtain
\[
 \frac{n}{2Q}\le\log_2 R_h\le(3+\pi/\epsilon)\frac nQ .
\]

\sect{Two active input bits suffice exactly}
We use a commutator recursion related to bounded-width branching programs \cite{barrington,amp}. The work bit is part of the input. The recursion must act as a scalar on both of its states.

\sub{Freeing a bit without losing data}
Apply a CNOT from $a$ to $c$ using $H$ on $c$, the allowed phase $(-1)^{ac}$ and $H$ on $c$ again. The second bit now stores $z=a\oplus c$. Equality is the conjunction of $[z=0]$ and the $n-1$ comparisons of $u,v$. It no longer depends on $a$. Apply the conditional sign to the whole space of $a$ and reverse the CNOT.

\sub{Leaf and recursion}
For inactive bits $r,s$ on opposite registers, use the two products
\[
 \frac{1-2a}{2}[r=0][s=0]+\frac{1-2a}{2}[r=1][s=1].
\]
Exactly one term contributes on agreement, yielding $\ii Z$ on $a$. Disagreement gives identity. The test $z=0$ needs just $(1-2a)[z=0]/2$. Negating the exponents implements the inverses.

Write $[P,W]=PWP^\dagger W^\dagger$, let $X,Y,Z$ be Pauli matrices and $T=\operatorname{diag}(1,e^{\ii\pi/4})$. On $a$, $T$ is one product with exponent $(a/4)\cdot1$ and $T^\dagger$ uses its negative (Lean \texttt{Two.tBuild}). This is where this construction uses the quarter grid. Direct multiplication gives
\[
 [\ii X,\ii(X+Y)/\sqrt2]=\ii Z,\qquad [\ii Z,\ii X]=-I_2.
\]
For subtree outputs $P,W$ equal to $\ii Z$ on success and $I_2$ on failure, form the commutator $[HPH,(TH)W(TH)^\dagger]$. The first identity propagates the invariant. At the root use $[P,HWH]$ to obtain the desired scalar. Whenever one test group fails, its identity makes the commutator trivial.

\sub{Cost}
Count both products and Hadamards. Split $m$ tests into $u=\lfloor m/2\rfloor$ and $v=\lceil m/2\rceil$. Charging two gates per leaf, an internal subtree costs $C(m)=2C(u)+2C(v)+12$, including inverses. For any power of two $p\le m\le2p$,
\[
 C(m)\le18pm-12p^2-4\le27m^2/4-4.
\]
Check $m=1,2$ for $p=1$. For $p>1$, apply the bound at $p/2$ to both children. The second inequality follows from $(3m-4p)^2\ge0$. The scalar root saves eight gates and the CNOTs add six. For $n=1$ use $[a=0][c=0]+[a=1][c=1]$. Thus $R+N_H\le27n^2/4$ in all cases. Only $a,c$ receive Hadamards. This proves the $b=2$ case of Theorem~\ref{th:main}(ii).

\sect{What the separation measures}
\sub{Exact diagonal reduction}
At zero error, write $S_z-\lambda_0\equiv[u=v]\pmod2$ as in Section 3. The table
\nopagebreak
\[
 \big((1-a)(1-c)+ac\big)(S_z-\lambda_0)
\]
is an exact diagonal exponent on the original registers. Each mask splits across the registers. Thus $R_1\le R_0\le 2(R_1+1)$ for exact costs at any fixed grid. The same construction is exact for approximate circuits inside the small-error window of Lemma~\ref{lem:lock}. The factor two is a conversion bound. We do not assert it is optimal.

\sub{Relation to polynomial methods}
Frankl and Wilson \cite{fw} bounded the size of uniform families with restricted intersections. Deza, Frankl and Singhi \cite{dfs} treated the prime-modulus setting under congruence assumptions on set sizes, as summarized in \cite[pp.~40--41]{bfks}. Babai et al.\ \cite[Thm.~1.2]{bfks} use separating polynomials for prime-power moduli. Their ground-set parameters differ from the real rank of the possibly nonsymmetric matrix here. We use this polynomial method with the binary digit test and the entrywise rank bound in Alon \cite[Lemma 2.3]{alon} and Bukh \cite[Lemma 10]{bukh}. We claim no new general polynomial rank inequality.

\sub{Workspace and cost conventions}
Shi \cite{shi} studies counts and layers of basis changes. We count distinct input positions. To see why the workspace restriction matters, suppose the first register has one extra borrowed bit at $b=2$. Use it as the sole active bit in the Section~6 tree on all $n$ comparisons, omitting the encoding CNOTs. For $n\ge2$ the root acts by $(-1)^{[x=y]}I_2$ on the borrowed bit, restoring any initial state. For $n=1$ use the direct diagonal construction.

Nie, Zi and Sun \cite[Thm.~7]{nie} derive a determinant-based lower bound for the exact ancilla-free synthesis of unitaries with determinant $-1$ in the CNOT and one-qubit gate model. Some one-qubit determinant phase in units of $\pi$ must be irrational or have an exponentially large reduced denominator. Here $\det V=(-1)^{2^n}=1$, and our error allows a common global phase. Section 3 instead retains a determinant for each conserved block. The resulting modular rank bound constrains the grid of bipartite products, which can act on all input bits. The $n/\log n$ scale concerns polynomial cost at fixed positive error.

Li et al.\ \cite{li} minimize the number of nonlocal two-qubit gates over balanced placements of data qubits across processors. Our partition is fixed. Gosset, Kothari and Wu \cite[Thm.~1.2]{gkw} also bound the $T$-count for diagonal approximation with ancillas. Here $R$ omits coherent evaluation of the factors, so the threshold does not price physical qubits against precision bits.

\sub{Bounded product magnitudes}
The lower bounds allow arbitrary functions on each register. In Section 6 and Appendix A, a comparison term touches at most the two bits being compared and one active bit. In Section 5 the factors test a code symbol computed from the input string. All three constructions can use $|p|\le1$ for every phase product $p$ in units of $\pi$. The agreement construction uses only $0$ and $1/L$. Taking inverses preserves the bound.

\sub{The integer grid}
At $b=0$, with two active positions, fixing the inactive bits leaves only sign diagonals and Hadamards. Every such diagonal is generated up to sign by $Z_a,Z_c,CZ$. Conjugation on signed real Pauli matrices is faithful modulo scalars since they span the matrix algebra. The script \texttt{real\_group.py} gives successive derived subgroup orders $1152,288,144,16,1$ for this projective group. At each balanced commutator level, conjugation preserves the current derived subgroup and the commutator belongs to the next one. This rules out preserving a nontrivial projective signal by arbitrarily deep balanced commutators with conjugations as in Appendix A. It gives no general lower bound. 

\sect{What the bounds imply at finite sizes}
Set $b=2$ and $n\ge2$. Here we count only products. Let $A_s(m)$ be the subtree count for $m$ tests, with $s=1$ when the first test is $z=0$ and $s=0$ otherwise. Keep that test in the left subtree. For $u=\lfloor m/2\rfloor$ and $v=\lceil m/2\rceil$,
\[
 A_s(1)=2-s,\qquad A_s(m)=2A_s(u)+2A_0(v)+4\quad(m\ge2).
\]
The scalar root removes four phase gates and the CNOTs add two. The construction therefore uses $U(n)=A_1(n)-2$ products before cancellations.

For one active bit define $L(n)$ as the least integer $r\ge0$ with $\binom{r+4}{4}\ge 2^{n-1}$. If the error is below $2\sin(\pi/32)$, Lemma~\ref{lem:lock} also gives $L_{\rm lock}(n)=2^{n-1}-1$. The tolerances $0.1$ and $0.2$ straddle this grid-locking threshold of approximately $0.196$ while both satisfy Theorem~\ref{th:lucas}.
\begin{center}\begin{minipage}{\linewidth}\centering\small\refstepcounter{table}\label{tab:cost}\textbf{Table \thetable.} Product bounds at $b=2$ before cancellation.\par\smallskip
\begin{tabular}{@{}rrrr@{}}
\toprule
$n$ & $L(n)$ & $L_{\rm lock}(n)$ & $U(n)$\\ \midrule
9&7&255&282\\
10&9&511&362\\
20&58&524,287&1,474\\
40&1,904&$2^{39}-1$&5,938\\
48&7,622&$2^{47}-1$&8,498\\
49&9,064&$2^{48}-1$&8,818\\
64&121,974&$2^{63}-1$&13,586\\
\bottomrule
\end{tabular}
\end{minipage}\end{center}
At tolerance $0.2$ the digit bound first strictly exceeds this construction budget at $n=49$. At tolerance $0.1$ the stronger bound first does so at $n=10$. These are comparisons of certificates. They do not locate a crossover in optimal circuit costs. For example, at $n=20$ and tolerance $0.2$, a lower bound of 58 and an upper bound of 1,474 leave the ordering unresolved.

\sub{A comparison including Hadamards}
At $b=2$ and every $n\ge64$, the exact circuit's \emph{total} instruction count is less than the product count $s$ of any one-position circuit below the error threshold in Theorem~\ref{th:lucas}. Indeed,
\[
 (8n^2)^4 < 2^{n-1}\le\binom{s+4}{4}\le(s+1)^4.
\]
The first inequality holds at 64 and persists since $(65/64)^8<2$. Thus $s\ge8n^2>27n^2/4$. The cutoff 64 is sufficient and need not be minimal. Table~\ref{tab:cost} compares products alone.

\sub{Sensitivity to the error metric}
The fixed-precision result concerns worst-case operator error. The identity has normalized trace overlap $1-2/d$ with the target, despite its operator error of $\sqrt2$ after phase optimization. A guarantee for average overlap alone would not require the circuit to implement the marked signs accurately.

\sect{Reproducibility and finite examples}
The \href{https://github.com/chinglinghsu/equality-phase-lean/tree/440e09785301317f60e5884baa424be26361abe4/scripts}{\texttt{scripts/} directory} at the commit cited in Section~10 contains all three Python scripts and their reference outputs. For Appendix A, \texttt{check\_b1.py} verifies exact block identities in SymPy and tests 10,000 tree costs. The examples below use \texttt{verify.py} with NumPy for the quarter-grid blocks and integer arithmetic for the residue and field calculations.

\sub{Binary digit test}
For $0\le b\le6$, the script takes $2t$ integral between $-2Q$ and $2Q$ and checks integer entries from $-2Q$ through $2Q-1$. It omits endpoints of the two open arcs, makes the common nonnegative shift and checks the parity of the resulting binomial coefficient. All 86,840 cases agree. This tests the implementation of the offset convention, not the general lower bound.

\sub{Exact two-position circuit}
For fixed $u,v$, the script constructs the $4\times4$ block in the order $00,01,10,11$ of $a,c$. For $n\ge2$ it evaluates the one- or two-product leaves, forms the root separately for $z=0,1$, and conjugates the combined block by the encoding CNOT. It checks the spectral norm against the exact signs before global phase optimization. The implementation splits odd lists into near-equal halves and uses two direct indicators for $n=1$.
\begin{center}\begin{minipage}{\linewidth}\centering\small\refstepcounter{table}\label{tab:blocks}\textbf{Table \thetable.} Numerical errors of the quarter-grid circuit.\par\smallskip\small
\begin{tabular}{@{}lrrrr@{}}\toprule
$n$ & 1 & 3 & 5 & 7\\\midrule
Blocks & 1 &16&256&4096\\
Maximum error & $0$ & $2.74\times10^{-15}$ & $8.28\times10^{-15}$ & $1.53\times10^{-14}$\\\bottomrule
\end{tabular}
\end{minipage}\end{center}

\sub{Agreement construction}
The examples use prime fields, low-to-high base-$q$ coefficients and evaluation points $0,\ldots,L-1$. We take $Q=L$. Exhaustive comparison of distinct pairs attains the upper endpoint $K-1$ in every row. Equal inputs attain residual phase zero. Consequently the two columns are exact distances up to rounding, respectively with phase fixed to zero and optimized as in Section 2.
\begin{center}\begin{minipage}{\linewidth}\centering\small\refstepcounter{table}\label{tab:agreement}\textbf{Table \thetable.} Agreement circuits with fixed and optimized phase.\par\smallskip\small
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$n$ & $q$ & $K$ & $L$ & $Lq$ & Fixed phase & Optimized $\Delta$\\\midrule
8&17&2&16&272&0.196034&0.098135\\
12&17&3&16&272&0.390181&0.196034\\
12&37&3&32&1184&0.196034&0.098135\\
13&67&3&64&4288&0.098135&0.049082\\\bottomrule
\end{tabular}
\end{minipage}\end{center}
The reference run, including the integer bounds in Section 8 and the omitted even sizes, is in \texttt{results.txt}. The cost column is an upper bound and includes unused symbol indicators.

\sect{Formal verification}
The \href{https://github.com/chinglinghsu/equality-phase-lean/actions/runs/50758036508}{GitHub Actions build} at \href{https://github.com/chinglinghsu/equality-phase-lean/tree/440e09785301317f60e5884baa424be26361abe4}{commit \texttt{440e09785301}} covers all 27 Lean modules, including \texttt{ExactLower.lean}, which proves the lower bound in Theorem~\ref{th:main}(i). The project uses Lean and Mathlib v4.24.0. A separate local axiom audit covers 16 declarations, ten of which are listed below.

\sub{What the checker establishes}
The circuit model starts with the conserved labels of Section 3. The reduction of general full-register circuits to these block families lies outside the formalization. The error test uses a single comparison phase on all normalized inputs. The lower bound uses the column argument and modular matrix bound. Both error conventions are verified for the agreement circuit.

The minimum cost theorem applies to every model between diagonal circuits and the one-position model with arbitrary local unitaries. The Hadamard-only model is instantiated explicitly. A polynomial bound means $R\le n^p$ eventually for some integer $p$. The precision schedule may be nonmonotone.

At $b=2$, a common state representation counts products and Hadamards on $a$ and $c$ separately. With no Hadamard on $c$, conversion to the block model and back preserves product count. The exact two-position construction translates into this language with the same total count. The strict comparison in Section 8 uses this common representation. The Lean comparison fixes the competing position to $a$. Extending it to any position uses the unformalized symmetry in Section~3.

For Appendix A, \texttt{Two.Half.Run.full} translates four-dimensional blocks into full-state circuits with the same phase instruction on \texttt{Grid 1}. Each product and each Hadamard counts once. The target equality holds on every input state with phase zero. The strict comparison above remains specific to $b=2$.

\sub{Principal Lean declarations}
\begin{center}\begin{minipage}{\linewidth}\centering\small\refstepcounter{table}\label{tab:lean}\textbf{Table \thetable.} Principal Lean declarations from the local audit.\par\smallskip\small
\begin{tabular}{@{}ll@{}}\toprule
Result & Name in \texttt{EqualityPhase}\\\midrule
Exact lower bound & \texttt{exact\_lower}\\
Approximate lower bound & \texttt{theorem2}\\
Agreement construction & \texttt{proposition1}\\
Explicit upper cost & \texttt{precision\_cost}\\
Precision equivalence & \texttt{threshold}\\
Uniform logarithmic bounds & \texttt{uniform\_cost}\\
Hadamard restriction & \texttt{hadamard\_threshold}\\
Two-position cost & \texttt{Two.counted\_exact}\\
Strict comparison & \texttt{Two.separation}\\
Half-grid synthesis & \texttt{Two.Half.half\_exact}\\\bottomrule
\end{tabular}
\end{minipage}\end{center}
The audited declarations depend on \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The lattice argument in Section 3, extension of the exact bound to unrestricted real products, model interpretation, positive-error grid-locking estimate in Section 3, the exact diagonal conversion in Section 7, the group computation in Section 7, the numerical tables and literature claims remain outside the formal check.

\sect{Conclusion}
For equality, refining the grid preserves every inactive $Z_j$ and leaves the invariant sectors unchanged. Yet for any fixed $0<\epsilon<2\sin(\pi/8)$ it recovers polynomial product cost, even with no basis changes, precisely when $Q=\Omega(n/\log n)$. Exact synthesis with at most one active position remains exponentially costly at every resolution. Allowing a second position, one in each register, permits quadratic total cost even on the half grid.

Can two positions also give polynomial cost at $b=0$, either exactly or at fixed small error? The optimal two-position count and the threshold for a prescribed polynomial degree remain open.

\sub{Use of generative AI}
OpenAI ChatGPT and Anthropic Claude were used extensively in developing the problem formulation, deriving the results, generating and checking proofs, searching for references, and writing and testing numerical code. Google Gemini also provided feedback on an earlier draft. ChatGPT generated the manuscript text, \LaTeX{} source and Lean project. AI cross-checks do not constitute independent human peer review. Responsibility for the manuscript rests with the author.

\appendix
\sect{Exact synthesis on the half grid}
Grier and Schaeffer \cite{gs} use the Clifford quotient on two qubits $\mathcal C_2/\mathcal P_2\cong S_6$ and the Barrington--Th\'erien theorem for $\mathrm{NC}^1$ hardness. We give explicit half-grid products, track the sign on each block and count the instructions that restore both inputs.
\begin{prop}\label{prop:half}
For $h=2$ and $b=1$, equality has an exact circuit with $R+N_H\le66n^2$.
\end{prop}
\begin{proof}
For $n=1$ use the two products in Section 6. Otherwise keep $a,c$ as a pair. With the remaining bits fixed, the desired action is $-Z_a Z_c$ if all $m=n-1$ inactive comparisons pass, and $I_4$ otherwise. We use a commutator tree in the spirit of \cite{barrington}. No initialization of the pair is required.

Put $S=\operatorname{diag}(1,\ii)$, $D=\operatorname{diag}(1,1,1,-1)$ and
\[
 A=-\ii S_a H_a S_a H_a,\qquad U=D H_a H_c D,\qquad V_{*}=D S_a.
\]
Here $D$ has exponent $ac$. For a leaf $e=[r=s]$, implement
$(-\ii)^e S_a^e H_a S_a^e H_a$. Each of the three phases uses two products, since $e=\sum_{t=0}^1[r=t][s=t]$ and the exponents are $-e/2$ or $ae/2$. Thus the leaf costs eight instructions and gives $A$ on success and $I_4$ otherwise.

For child outputs $P,W$ use $V_{*}^\dagger[P,UWU^\dagger]V_{*}$. The identities
\[
 [A,UAU^\dagger]=V_{*}AV_{*}^\dagger,\qquad
 J[A,Z_a]J^\dagger=-\ii Z_a,\quad J=H_a S_a^\dagger
\]
follow by multiplication, using $A=\frac12\left(\begin{smallmatrix}1-\ii&-1-\ii\\1-\ii&1+\ii\end{smallmatrix}\right)\otimes I_2$. The first identity propagates success. Either failed child makes the commutator trivial. For the final output $P$ put $B=J[P,Z_a]J^\dagger$. With $F$ the swap of $a,c$, return $BFBF$. On success the two factors $-\ii Z_a$ and $-\ii Z_c$ give precisely the required sign. On failure $F^2=I_4$.

For a balanced split into $u,v$ the tree cost satisfies $C(1)=8$ and $C(m)=2C(u)+2C(v)+20$ with overhead $4\cdot4+2\cdot2=20$ from four uses of $U$ and two of $V_{*}$, counting inverses. As in Section 6, for dyadic $p\le m\le2p$,
\[
 C(m)=\tfrac{44}{3}(3pm-2p^2)-\tfrac{20}{3}
 \le\tfrac{33}{2}m^2-\tfrac{20}{3}.
\]
Indeed the formula holds at $m=1,2$ and substitution at $p/2$ proves the recursion. The inequality uses $(3m-4p)^2\ge0$. Each $B$ adds two copies of $Z_a$ and four instructions for $J,J^\dagger$ to two copies of $P$ or its inverse. Each swap takes three CNOTs at three instructions each. The overhead is $2\cdot6+2\cdot9=30$. Thus the total is $4C(n-1)+30\le66n^2$.
\end{proof}
\end{document}